\documentclass[11pt]{amsart}
\newcommand{\versiondate}{December 23, 2026}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The p-adic Lang\textendash Rohrlich theorem at every prime},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 1, \versiondate}
}

\newcommand{\BakIthm}{13.2}
\newcommand{\BakIprop}{15.29}
\newcommand{\BakIdef}{15.27}
\newcommand{\BakIlem}{15.26}
\newcommand{\BakIsecReal}{13.1}
\newcommand{\BakIsecRead}{13.2}
\newcommand{\BakIsecThm}{13.3}
\newcommand{\BakIsecProof}{20}
\newcommand{\BakIsecTwo}{17.2}
\newcommand{\BakIremScope}{13.3}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem*{citedthm}{Theorem}
\newtheorem*{citedprop}{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\A}{\mathbb{A}}

\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Cp}{\mathbb{C}_p}
\newcommand{\Qp}{\mathbb{Q}_p}
\newcommand{\Zp}{\mathbb{Z}_p}
\newcommand{\Fpbar}{\overline{\mathbb{F}}_p}
\newcommand{\Gp}{\Gamma_p}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\crys}{\mathrm{crys}}
\newcommand{\cO}{\mathcal{O}}

\newcommand{\cV}{\mathcal{V}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\fz}{\mathfrak{z}}
\newcommand{\Odd}{\mathrm{Odd}}
\newcommand{\doteqa}{\mathrel{\dot{=}}}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Span}{span}

\DeclareMathOperator{\Fil}{Fil}

\title[The $p$-adic Lang--Rohrlich theorem at every prime]{The $p$-adic Lang--Rohrlich theorem\\ at every prime}

\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}
\date{Version 1, \versiondate}


\begin{document}

\begin{abstract}
Let $N\ge3$ and let $p$ be a prime not dividing $N$, with $p=2$ allowed.  We determine all
algebraic relations over $\Qbar$ among the values $\Gp(j/N)$, $1\le j\le N-1$, of Morita's
$p$-adic gamma function.  A monomial $\prod_j\Gp(j/N)^{m_j}$ is algebraic if and only if $m$ lies
in the kernel of the integer matrix $\bigl(\langle ptj\rangle-\langle tj\rangle\bigr)$, with rows
$t\in(\Z/N\Z)^\times$, where $\langle x\rangle$ is the least non-negative residue modulo $N$.  The
transcendence degree of every subfamily is the rank of the corresponding columns, and that of the
whole family is the number of odd Dirichlet characters $\chi$ modulo $N$ with $\chi(p)\ne1$.  This
number is $\varphi(N)/2$ when $-1$ is a power of $p$ modulo $N$, and
$\varphi(N)/2-\varphi(N)/(2f)$ otherwise, where $f$ is the order of $p$ modulo $N$.  The ideal of
polynomial relations is a prime binomial ideal.  Up to taking roots, every multiplicative relation
is a product of the relations given by the reflection formula, the Gauss multiplication formula and
the Gross--Koblitz formula, and taking roots cannot be avoided.  This answers a question of Chang,
Wei and Yu, affirmatively up to taking roots.  The proof applies a transcendence theorem for the $p$-adic periods of abelian
varieties, proved in a companion paper, to the Jacobian of the Fermat curve of degree $N$ and to
the Frobenius endomorphism of its reduction modulo $p$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Morita's gamma function}

Fix a prime $p$, an algebraic closure $\overline{\Q}_p$ of $\Qp$ with completion $\Cp$, and write
$\Qbar$ for the algebraic closure of $\Q$ in $\Cp$.  Morita's $p$-adic gamma function \cite{Mor75}
is the continuous function $\Gp\colon\Zp\to\Zp^\times$ with
\[
  \Gp(n)=(-1)^n\prod_{\substack{1\le j<n\\ p\nmid j}}j\qquad(n\ge1).
\]
For $x,y\in\Cp^\times$ write $x\doteqa y$ if $x/y\in\Qbar^\times$.  For an integer $N\ge2$ prime to
$p$ the values $\Gp(j/N)$ satisfy three classical families of multiplicative relations modulo
$\Qbar^\times$: the reflection formula $\Gp(x)\Gp(1-x)=\pm1$, the Gauss multiplication formula,
and the Gross--Koblitz formula, proved in \cite[Theorem~1.7, p.~571]{GK79} for odd $p$ and in
\cite[Theorem~4, p.~168]{Rob01} for every prime $p$, including $p=2$ (``valid for all primes'',
\cite[p.~157]{Rob01}), by which the
product of the values of $\Gp$ along an orbit of multiplication by $p$ on $(1/N)\Z/\Z$ is
algebraic.  Kahn and Otsubo prove a $p$-adic analogue of the Gross--Deligne conjecture for the $p$-adic
periods of rank-one abelian motives \cite[Theorem~4.44, p.~49]{KO26} and, through the Gross--Koblitz
formula, recover a formula of Kashio, quoted in \cite[Proposition~4.45, p.~50]{KO26}, expressing the
$p$-adic periods of Fermat curves by values of $\Gp$; these results establish relations between $p$-adic
periods and values of $\Gp$, and do not concern transcendence or the completeness of such relations.  For the complex gamma function the conjecture of Rohrlich and Lang \cite[p.~40-03]{Lan78}
predicts that the analogous relations generate all algebraic relations among the values
$\Gamma(j/N)$ and $\pi$; this has been proved by Goel \cite[Theorem~1.2]{Goe26} (see also
\cite[Theorem~1.2]{ZY26} and \cite[Theorem~1.2]{Wan26}, where it is derived from the same period
theorem on which Goel's proof rests).
Chang, Wei and Yu \cite[\S1.1, pp.~1--2]{CWY24} proved the analogue of this statement for the
$v$-adic arithmetic gamma values of a rational function field over a finite field, with Thakur's
analogue of the Gross--Koblitz formula in the role of the Gross--Koblitz formula
\cite[Theorem~1.4.1]{CWY24}, and asked whether there is a ``$p$-adic Lang--Rohrlich phenomenon'':
whether the relations coming from the functional equations of $\Gp$, together with the
Gross--Koblitz formula, account for all algebraic relations among the values of $\Gp$ at rational
arguments.  For the function itself, Adamus \cite{Ada21} proved that $\Gp$ is differentially
transcendental over $\Cp(X)$; this concerns the function, not its values.

\subsection{The theorem}

A Dirichlet character $\chi$ modulo $N$ is \emph{odd} if $\chi(-1)=-1$, and $\langle p\rangle$ denotes the
subgroup of $(\Z/N\Z)^\times$ generated by $p$.

\begin{theorem}\label{thm:main}
Let $N\ge 3$ and let $p$ be a prime with $p\nmid N$.  Put $G=(\mathbb{Z}/N\mathbb{Z})^\times$,
$d=\varphi(N)/2$ and $f=\operatorname{ord}_N(p)$.  For $x\in\mathbb{Z}$ let
$\langle x\rangle\in\{0,\dots,N-1\}$ be its least non-negative residue modulo $N$.  Let $M_{p,N}$
be the integer matrix with rows indexed by $t\in G$, columns indexed by $1\le j\le N-1$, and entries
\[
  M_{p,N}[t,j]=\langle ptj\rangle-\langle tj\rangle ,
\]
and put $L_{p,N}=\{m\in\mathbb{Z}^{N-1}: M_{p,N}\,m=0\}$.  Let $\overline{\mathbb{Q}}$ denote the
algebraic closure of $\mathbb{Q}$ in $\mathbb{C}_p$.  For a Dirichlet character $\chi$ modulo $N$ let
$\chi^*$ be the primitive character inducing it and $f_\chi$ its conductor.  Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For $m\in\mathbb{Z}^{N-1}$ one has $\prod_{j=1}^{N-1}\Gamma_p(j/N)^{m_j}\in\overline{\mathbb{Q}}^\times$
      if and only if $m\in L_{p,N}$.
\item For every $J\subseteq\{1,\dots,N-1\}$, the transcendence degree of
      $\overline{\mathbb{Q}}(\Gamma_p(j/N): j\in J)$ over $\overline{\mathbb{Q}}$ equals the rank of the
      columns of $M_{p,N}$ indexed by $J$.
\item $\operatorname{trdeg}_{\overline{\mathbb{Q}}}\overline{\mathbb{Q}}(\Gamma_p(j/N):1\le j\le N-1)
      =\#\{\chi \bmod N \text{ odd}: \chi(p)\ne 1\}$.  This number equals $d$ if $-1\in\langle p\rangle$
      and $d-d/f$ otherwise.
\item $\operatorname{trdeg}_{\overline{\mathbb{Q}}}\overline{\mathbb{Q}}(\Gamma_p(j/N):1\le j\le N-1,\ (j,N)=1)
      =\#\{\chi \bmod N \text{ odd}: \chi(p)\ne 1,\ \chi^*(\ell)\ne 1 \text{ for every prime }
      \ell\mid N \text{ with } \ell\nmid f_\chi\}$.
\item The ideal of polynomials $P\in\overline{\mathbb{Q}}[Y_1,\dots,Y_{N-1}]$ with
      $P(\Gamma_p(1/N),\dots,\Gamma_p((N-1)/N))=0$ is the prime ideal generated by the binomials
      $Y^{m^+}-\lambda(m)\,Y^{m^-}$, $m\in L_{p,N}$, where
      $\lambda(m)=\prod_j\Gamma_p(j/N)^{m_j}\in\overline{\mathbb{Q}}^\times$.  The lattice $L_{p,N}$ is
      saturated, and after each $Y_j$ is rescaled by a suitable element of $\overline{\mathbb{Q}}^\times$
      this ideal becomes the lattice ideal of $L_{p,N}$.  For $J\subseteq\{1,\dots,N-1\}$, the ideal of
      polynomial relations over $\overline{\mathbb{Q}}$ among the $\Gamma_p(j/N)$, $j\in J$, is
      generated in the same way by the $m\in L_{p,N}$ supported on $J$.
\item $L_{p,N}$ is the saturation in $\mathbb{Z}^{N-1}$ of the lattice generated by the following
      vectors, where $e_1,\dots,e_{N-1}$ is the standard basis and $e_0:=0$:
      the vectors $e_j+e_{N-j}$ for $1\le j\le N-1$ \textup{(}reflection formula\textup{)};
      the vectors $\sum_{h=0}^{m-1}e_{\langle j+hN/m\rangle}-e_{\langle mj\rangle}$ for $m\mid N$, $m\ge 2$,
      and $1\le j\le N-1$ \textup{(}Gauss multiplication formula\textup{)};
      and the vectors $\sum_{i=0}^{f_j-1}e_{\langle p^i j\rangle}$ for $1\le j\le N-1$, where $f_j$ is
      the length of the orbit of $j$ under multiplication by $p$ modulo $N$ \textup{(}Gross--Koblitz
      formula\textup{)}.
      The saturation cannot be omitted in general: the index of the lattice generated by these vectors
      in $L_{p,N}$ is $2$ for $(N,p)=(21,31)$ and $4$ for $(N,p)=(55,89)$.
\end{enumerate}
\end{theorem}

Here $m^+$ and $m^-$ are the vectors with entries $\max(m_j,0)$ and $\max(-m_j,0)$, and
$Y^m=\prod_jY_j^{m_j}$; the binomial attached to $m$ vanishes at $(\Gp(j/N))_j$ by~(1).  By
\emph{saturated} we mean that $L_{p,N}=(L_{p,N}\otimes\Q)\cap\Z^{N-1}$, and the saturation of a
subgroup $\Lambda\subseteq\Z^{N-1}$ is $(\Lambda\otimes\Q)\cap\Z^{N-1}$.  The \emph{lattice ideal}
of $L_{p,N}$ is the ideal generated by the binomials $Y^{m^+}-Y^{m^-}$, $m\in L_{p,N}$.  The case
$p=2$ is included, and then $N$ is odd.  The two values in~(6) are the results of an exact
computation of Smith normal forms of integer matrices.

The arguments $x\in\Q\cap\Zp$ of all denominators can be treated at once.  Let
$\widehat\Z^{(p')\times}=\varprojlim_M(\Z/M\Z)^\times$, the limit over the integers $M\ge1$ prime to
$p$, on which multiplication by $p$ is a bijection.  For $x\in\Q\cap\Zp$ let $g_x$ be the locally
constant function
\[
  g_x(t)=\{ptx\}-\{tx\}\qquad\bigl(t\in\widehat\Z^{(p')\times}\bigr),
\]
where $\{\cdot\}$ is the fractional part; $g_x$ factors through $(\Z/M\Z)^\times$ for any $M$
prime to $p$ with $Mx\in\Z$.  Let $U^-$ be the $\Q$-vector space of functions on
$\widehat\Z^{(p')\times}$ spanned by the functions $t\mapsto\{tx\}-\tfrac12$, $x\in(\Q\cap\Zp)\setminus\Z$,
and let $S$ act on functions by $(S\phi)(t)=\phi(pt)$.

\begin{theorem}\label{thm:allN}
Let $X\subset\Q\cap\Zp$ be finite.  Then
\[
  \trdeg_{\Qbar}\Qbar\bigl(\Gp(x):x\in X\bigr)=\dim_\Q\Span\{g_x:x\in X\},
\]
and for integers $m_x$ one has $\prod_{x\in X}\Gp(x)^{m_x}\in\Qbar^\times$ if and only if
$\sum_xm_xg_x=0$.  Equivalently to the second assertion, the map sending the class of $\Gp(x)$ to
$\beta_x+(U^-)^S$, where $\beta_x(t)=\{tx\}-\tfrac12$, if $x\notin\Z$, and to $0$ if $x\in\Z$, is a
well-defined isomorphism from the $\Q$-vector space spanned by the classes of the numbers $\Gp(x)$,
$x\in\Q\cap\Zp$, in $\Cp^\times/\Qbar^\times$ onto $U^-/(U^-)^{S}$, the quotient of $U^-$ by its subspace
of $S$-invariant functions.
\end{theorem}

\subsection{Relation to the complex case and to earlier results}

Let $b$ be the matrix with rows $t\in G$, columns $1\le j\le N-1$ and entries
$b[t,j]=\langle tj\rangle/N-\tfrac12$.  Its kernel $\ker b=\{m\in\Z^{N-1}:bm=0\}$ is the lattice of
Koblitz and Ogus \cite[Appendix]{Del79}.  By the theorem of Deligne, Koblitz and Ogus
\cite[Appendix by Koblitz and Ogus, theorem on p.~345]{Del79} and the theorem of Goel
\cite[Theorem~1.2]{Goe26} (see also \cite{ZY26,Wan26}), a vector $m\in\Z^{N-1}$ lies in $\ker b$ if
and only if $\pi^{-\sum_jm_j}\prod_j\Gamma(j/N)^{2m_j}$ is algebraic.
The lattice $\ker b$ is the saturation of the lattice generated by the reflection and multiplication
vectors of Theorem~\ref{thm:main}(6) (Lemma~\ref{lem:kubert}; over $\Q$ this is Kubert's theorem on
the universal odd distribution \cite{Kub79}; on saturation questions for gamma monomials see also
Das \cite{Das00}).  When $-1\in\langle p\rangle$ one has $L_{p,N}=\ker b$, so the $p$-adic
values and the complex values satisfy the same multiplicative relations.  Otherwise
$L_{p,N}\supsetneq\ker b$, the quotient $\Z^{N-1}/L_{p,N}$ has rank $d-d/f$, and $L_{p,N}\otimes\Q$
is spanned by $\ker b$ and the Gross--Koblitz vectors.  (Indeed $\ker b\subseteq L_{p,N}$ by
\eqref{eq:Mcolumns}; both lattices are saturated; $\ker b$ has rank $N-1-d$ by Lemma~\ref{lem:kubert},
and $L_{p,N}$ has rank $N-1-\rank M_{p,N}=N-1-\dim(S-1)\Odd(G)$ by \eqref{eq:Mcolumns} and
Lemma~\ref{lem:span}, which Lemma~\ref{lem:count} evaluates; the last assertion is the proof of
part~(6) in \S\ref{sec:six}.)  For example, for $N=7$ and $p\equiv2,4\pmod7$ the number
$\Gp(1/7)\Gp(2/7)\Gp(4/7)$ is algebraic by the Gross--Koblitz formula, while $\Gp(1/7)$ and $\Gp(2/7)$ are
algebraically independent, since the columns $1$ and $2$ of $M_{p,7}$ have a nonzero $2\times2$ minor
(it is $-7$ in the rows $t=1,2$).

The inclusion of the vectors listed in Theorem~\ref{thm:main}(6) in $L_{p,N}$, and with it the upper
bound $\trdeg\le\#\{\chi\text{ odd}:\chi(p)\ne1\}$ in~(3), follow from the reflection, Gauss
multiplication and Gross--Koblitz formulas alone (Remark~\ref{rem:classical}).  The content of
Theorem~\ref{thm:main} is that there are no further relations.

Several cases of Theorem~\ref{thm:main} were known.  When $p^a\equiv-1\pmod N$ for some $a\ge1$,
parts (2) and (3) are \cite[Theorem~2]{Bak26c}, part~(1) is the equivalence of (i) and (ii) in
\cite[Corollary~4]{Bak26c}, part~(4) is \cite[Theorem~2(b)]{Bak26a}, and the description of the
algebraic monomials and of the ideal of relations in \cite[Theorem~2(d)]{Bak26a} is contained in parts
(1), (5) and~(6).
For every $p\nmid N$, part~(2) shows that the upper bound $\dim_\Q W_S$ of
\cite[Theorem~3]{Bak26a} is the transcendence degree of every sublist: the space $W_S$ there is
spanned by the functions $(1-P_D)B_j$ for $j$ in the sublist, where $P_D$ is the average over
$\langle p\rangle$, and the operator $S$ of \S\ref{sec:lattices} satisfies
$S-1=(S-1+P_D)(1-P_D)$, with $S-1+P_D$ invertible on odd functions.  For $N=7$ and $p\equiv2,4\pmod7$, part~(1)
gives the transcendence of $\Gp(\langle2j\rangle/7)/\Gp(j/7)^2$, $1\le j\le6$, and parts (2) and (3)
give the algebraic independence of $\Gp(1/7)$ and $\Gp(2/7)$ and the transcendence degree~$2$ of the
values $\Gp(j/7)$; these are the first three assertions of \cite[Theorem~3]{Bak26b}.

\subsection{The method}

The values $\Gp(j/N)$ enter through the Frobenius of the Fermat curve $x^N+y^N=1$.  In the
algebraic de Rham basis $\omega_{a,b}$ of its first cohomology, the linear crystalline Frobenius
over $\Zp$ maps $\omega_{a,b}$ to $c_{a,b}\,\omega_{\langle pa\rangle,\langle pb\rangle}$, and
$c_{a,b}$ is a quotient of three values of $\Gp$ up to an algebraic factor
\cite[Proposition~8.3]{Bak26c}; this is the formula of Dwork and Coleman \cite{Dwo83,Col90} (compare
the $p$-adic Chowla--Selberg formula of Ogus \cite{Ogu90}).
Since the curve is defined over $\Z[1/N]$, the Frobenius of its reduction is an endomorphism of the
reduction of the Jacobian $J_N$, and the numbers $c_{a,b}$ are coordinates, in an algebraic frame,
of this endomorphism carried to de Rham cohomology by the comparison of Berthelot and Ogus.  A
theorem of the companion paper \cite[Theorem~\BakIthm(c)]{BakI}, quoted as
Theorem~\ref{thm:companion} below, determines the ideal of all algebraic relations among such
coordinates in terms of the Mumford--Tate group of $J_N$.  For Andr\'e's $p$-adic periods and the
$p$-adic analogue of the Grothendieck period conjecture see Ancona and Fr\u{a}\c{t}il\u{a}
\cite[\S8]{AF25}; the relation of \cite[Theorem~\BakIthm]{BakI} to their Conjecture~8.3 is explained
in \cite[Remark~\BakIremScope(3)]{BakI}.  The Mumford--Tate group of $J_N$ is a torus, and its characters
can be computed from the Hodge types of the classes $\omega_{a,b}$.  The rest of the proof is
linear algebra on functions on $G$.

\section{Lattices and characters}\label{sec:lattices}

In this section $N\ge3$, $p\nmid N$, $G=(\Z/N\Z)^\times$ and $d=\varphi(N)/2$.  Functions on $G$
take values in $\Q$ unless stated otherwise.  Let $\Odd(G)$ be the space of functions $\phi$ on
$G$ with $\phi(-t)=-\phi(t)$, and let $S$ act on functions on $G$ by $(S\phi)(t)=\phi(pt)$.  For
$j\in\Z$ put
\[
  B_j(t)=\frac{\langle tj\rangle}N-\frac12\quad\text{if }N\nmid j,\qquad B_j=0\quad\text{if }N\mid j .
\]
Then $B_j(-t)=-B_j(t)$, since $\langle -y\rangle=N-\langle y\rangle$ for $N\nmid y$, so
$B_j\in\Odd(G)$; moreover $B_j(tu)=B_{uj}(t)$ for $u\in G$, $SB_j=B_{pj}$, and the column of the
matrix $b$ of \S\ref{sec:intro} indexed by $j$ is $B_j$.  Since
$\langle ptj\rangle-\langle tj\rangle=N\bigl(B_j(pt)-B_j(t)\bigr)$, the column of $M_{p,N}$ indexed by
$j$ is
\begin{equation}\label{eq:Mcolumns}
  M_{p,N}[\,\cdot\,,j]=N\,(S-1)B_j .
\end{equation}

\begin{lemma}\label{lem:span}
The functions $B_j$, $1\le j\le N-1$, span $\Odd(G)$, which has dimension $d$.
\end{lemma}

\begin{proof}
This is \cite[Lemma~8.2]{Bak26c}, where $B_m$ is written $\beta_m$ and $\Odd(G)$ is written
$\mathcal W_K$ for $K=\Q(\zeta_N)$.
\end{proof}

Over $\C$, the characters of $G$ form a basis of the functions on $G$, and $\Odd(G)\otimes\C$ has
the odd characters as a basis.  A character $\psi$ satisfies $S\psi=\psi(p)\psi$.

\begin{lemma}\label{lem:count}
The space $(S-1)\Odd(G)$ has dimension $\#\{\psi\text{ odd}:\psi(p)\ne1\}$, and this number is $d$ if
$-1\in\langle p\rangle$ and $d-d/f$ otherwise, where $f=\ord_N(p)$.
\end{lemma}

\begin{proof}
On the basis of odd characters of $\Odd(G)\otimes\C$, $S-1$ acts diagonally with eigenvalues
$\psi(p)-1$, so the dimension of its image is the number of odd $\psi$ with $\psi(p)\ne1$.  An odd
$\psi$ with $\psi(p)=1$ is trivial on $\langle p\rangle$.  If $-1\in\langle p\rangle$ there is no such
$\psi$.  Otherwise these $\psi$ are the characters of $G/\langle p\rangle$, a group of order $2d/f$,
that take the value $-1$ at the image of $-1$, an element of order $2$; there are $d/f$ of them.
\end{proof}

\begin{lemma}\label{lem:coprime}
Let $\Xi$ be the set of odd characters $\chi$ modulo $N$ such that $\chi^*(\ell)\ne1$ for every prime
$\ell\mid N$ with $\ell\nmid f_\chi$.  Then the functions $B_j$, $j\in G$, span a subspace of
$\Odd(G)$ whose complexification is $\bigoplus_{\chi\in\Xi}\C\chi$.
\end{lemma}

\begin{proof}
For $j\in G$, $B_j(t)=B_1(tj)$, so the $B_j$, $j\in G$, are the translates of $B_1$.  The span of the
translates of a function $\phi$ on the finite abelian group $G$ is, after extension of scalars to
$\C$, the sum of the lines $\C\chi$ over the characters $\chi$ with
$\widehat\phi(\chi):=\sum_{t\in G}\overline{\chi(t)}\phi(t)\ne0$, since translation acts on the
character basis diagonally and $\phi=|G|^{-1}\sum_\chi\widehat\phi(\chi)\chi$.  As $B_1$ is odd,
$\widehat{B_1}(\chi)=0$ for even $\chi$.  Let $\chi$ be odd, let $\psi=\overline{\chi^*}$, a primitive
odd character of conductor $f_\chi\ge3$, and let $r$ be the product of the primes dividing $N$ and not
dividing $f_\chi$.  Since $\sum_{t\in G}\overline{\chi(t)}=0$,
\[
  \widehat{B_1}(\chi)=\frac1N\sum_{\substack{1\le t\le N\\(t,N)=1}}\psi(t)\,t
  =\sum_{e\mid r}\mu(e)\,\frac1N\sum_{\substack{1\le t\le N\\ e\mid t}}\psi(t)\,t ,
\]
where $\psi(t)=0$ when $(t,f_\chi)>1$ and the inclusion--exclusion over $e\mid r$ removes the $t$
divisible by a prime of $r$.  Writing $t=eu$ with $1\le u\le N/e$, the inner sum is
$\psi(e)\,(e/N)\sum_{u=1}^{N/e}\psi(u)\,u$.  For a multiple $K$ of $f_\chi$ one has
$\frac1K\sum_{u=1}^{K}\psi(u)u=B_{1,\psi}$, where $B_{1,\psi}=f_\chi^{-1}\sum_{u=1}^{f_\chi}\psi(u)u$:
grouping $u=v+if_\chi$ with $1\le v\le f_\chi$ and $0\le i<K/f_\chi$ gives
$\sum_{u=1}^K\psi(u)u=(K/f_\chi)\sum_v\psi(v)v+f_\chi\sum_ii\sum_v\psi(v)$, and $\sum_v\psi(v)=0$.  Here
$K=N/e$ is a multiple of $f_\chi$, because $f_\chi\mid N$ and $(e,f_\chi)=1$.  Hence
\[
  \widehat{B_1}(\chi)=B_{1,\psi}\sum_{e\mid r}\mu(e)\psi(e)=B_{1,\psi}\prod_{\ell\mid r}\bigl(1-\psi(\ell)\bigr).
\]
Here $B_{1,\psi}\ne0$ for the primitive odd character $\psi$, by the proof of \cite[Lemma~8.2]{Bak26c}, and
$\psi(\ell)\ne1$ if and only if $\chi^*(\ell)\ne1$.  So $\widehat{B_1}(\chi)\ne0$ exactly for $\chi\in\Xi$.
\end{proof}

\begin{lemma}\label{lem:monomial}
Let $\lambda_1,\dots,\lambda_n\in\Qbar^\times$ and $k_1,\dots,k_n\in\Z^r$.  The kernel of the
$\Qbar$-algebra homomorphism
\[
  \rho\colon\Qbar[Y_1,\dots,Y_n]\to\Qbar[W_1^{\pm1},\dots,W_r^{\pm1}],\qquad Y_j\mapsto\lambda_jW^{k_j},
\]
is a prime ideal, generated by the binomials $Y^{m^+}-\lambda^mY^{m^-}$ for $m$ in
$\Lambda=\{m\in\Z^n:\sum_jm_jk_j=0\}$, where $\lambda^m=\prod_j\lambda_j^{m_j}$.
\end{lemma}

\begin{proof}
The kernel is prime because the target is a domain.  For $m\in\Lambda$, $\rho(Y^{m^+})=\lambda^{m^+}
W^{\sum_jm^+_jk_j}$ and $\rho(Y^{m^-})=\lambda^{m^-}W^{\sum_jm^-_jk_j}$ with equal exponents of $W$,
so the binomials lie in the kernel.  Let $I$ be the ideal they generate.  For $u,v\in\Z_{\ge0}^n$ with
$u-v\in\Lambda$, let $c$ be the componentwise minimum of $u$ and $v$; then $u-c=(u-v)^+$ and
$v-c=(u-v)^-$, so $Y^u-\lambda^{u-v}Y^v=Y^c\bigl(Y^{(u-v)^+}-\lambda^{u-v}Y^{(u-v)^-}\bigr)\in I$.
Let $P=\sum_ua_uY^u$ lie in the kernel.  Group the exponents $u$ into classes for the relation
$u-v\in\Lambda$, and choose a representative $v_C$ in each class $C$.  Modulo $I$,
$P\equiv\sum_C\bigl(\sum_{u\in C}a_u\lambda^{u-v_C}\bigr)Y^{v_C}$, and
$\rho(P)=\sum_C\bigl(\sum_{u\in C}a_u\lambda^{u-v_C}\bigr)\lambda^{v_C}W^{\sum_j(v_C)_jk_j}$.  Distinct
classes give distinct monomials in $W$, which are linearly independent, so every coefficient
$\sum_{u\in C}a_u\lambda^{u-v_C}$ vanishes and $P\in I$.
\end{proof}

We also use the following elementary fact.  If $\Lambda\subseteq\Z^r$ is a subgroup of rank $s$
and $w_\kappa=W^\kappa$ for $\kappa\in\Lambda$, then the subfield of $\Qbar(W_1,\dots,W_r)$
generated over $\Qbar$ by the $\lambda_\kappa w_\kappa$, for any $\lambda_\kappa\in\Qbar^\times$ and
any set of $\kappa$ generating $\Lambda$, is the fraction field of $\Qbar[\Lambda]$, which is a ring of
Laurent polynomials in $s$ variables, so its transcendence degree over $\Qbar$ is $s$.  The
same holds with $\Z^r$ replaced by the character group of a split torus.

\begin{lemma}\label{lem:kubert}
Let $\Lambda_{\mathrm{std}}\subseteq\Z^{N-1}$ be the lattice generated by the reflection and
multiplication vectors of Theorem~\textup{\ref{thm:main}(6)}.  Then
$\Lambda_{\mathrm{std}}\otimes\Q=\ker b\otimes\Q$, so $\ker b$ is the saturation of
$\Lambda_{\mathrm{std}}$, and $\ker b$ has rank $N-1-d$.
\end{lemma}

\begin{proof}
Let $\bar B(y)=\{y\}-\tfrac12$ for $y\in\R\setminus\Z$ and $\bar B(y)=0$ for $y\in\Z$, so that
$B_j(t)=\bar B(tj/N)$ for all $j$.  For $m\ge1$ and $y\in\R$,
\begin{equation}\label{eq:distribution}
  \sum_{h=0}^{m-1}\bar B\Bigl(y+\frac hm\Bigr)=\bar B(my).
\end{equation}
If $my\notin\Z$, then no $y+h/m$ is an integer and
$\sum_h\{y+h/m\}=my+\frac{m-1}2-\sum_h\lfloor y+h/m\rfloor=\{my\}+\frac{m-1}2$ by Hermite's identity
$\sum_h\lfloor y+h/m\rfloor=\lfloor my\rfloor$, which gives \eqref{eq:distribution}.  If $my\in\Z$, the
numbers $y+h/m$ are, modulo $\Z$, the numbers $i/m$, $0\le i<m$; one is an integer and the others
contribute $\sum_{i=1}^{m-1}(i/m-\frac12)=0$, and $\bar B(my)=0$.

\emph{Inclusion.}  The reflection vectors lie in $\ker b$ since $B_j+B_{N-j}=0$.  Let $m\mid N$,
$m\ge2$, $1\le j\le N-1$ and $t\in G$.  As $t$ is prime to $m$, $th$ runs over the residues modulo
$m$ when $h$ does, so \eqref{eq:distribution} at $y=tj/N$ gives
$\sum_{h=0}^{m-1}B_{\langle j+hN/m\rangle}(t)=\sum_h\bar B(tj/N+th/m)=\bar B(mtj/N)=B_{\langle mj\rangle}(t)$,
with $B_0=0$ matching $e_0=0$.  So $\Lambda_{\mathrm{std}}\subseteq\ker b$.

\emph{Dimension.}  By Lemma~\ref{lem:span}, $b$ has rank $d$, so $\ker b$ has rank $N-1-d$.  It
remains to show that the space $D$ of linear forms on $\Q^{N-1}$ vanishing on $\Lambda_{\mathrm{std}}$
has dimension at most $d$.  Identify a linear form with the function $\phi$ on $(1/N)\Z/\Z$ given by
$\phi(j/N)=\phi(e_j)$ and $\phi(0)=0$.  Then $\phi\in D$ if and only if $\phi$ is odd and
$\sum_{h=0}^{m-1}\phi(x+h/m)=\phi(mx)$ for every $m\mid N$, $m\ge2$, and every $x\ne0$ in $(1/N)\Z/\Z$.
The group $G$ acts on $(1/N)\Z/\Z$ by multiplication, and these conditions are stable under it, so
$D\otimes\C=\bigoplus_\psi D_\psi$, where $D_\psi$ consists of the $\phi$ with $\phi(tx)=\psi(t)\phi(x)$
for all $t,x$.  If $\psi$ is even, an element of $D_\psi$ is even and odd, hence zero.  Let $\psi$ be odd,
of conductor $F$, and $\phi\in D_\psi$.  For $M\mid N$ the points of exact order $M$ form one $G$-orbit,
so $\phi$ is determined on them by $c_M=\phi(1/M)$; if $t\equiv1\pmod M$ then
$\psi(t)c_M=\phi(t/M)=c_M$, so $c_M=0$ unless $\psi$ is trivial on the kernel of
$G\to(\Z/M\Z)^\times$, that is, unless $F\mid M$.  Let $F\mid M'$, $\ell$ a prime and $\ell M'\mid N$,
and apply the relation with $m=\ell$ at $x=1/(\ell M')$, so that $mx=1/M'$ and
$x+h/\ell=(1+hM')/(\ell M')$.  If $\ell\mid M'$, all $1+hM'$ are prime to $\ell M'$ and congruent to $1$
modulo $F$, so the relation reads $\ell c_{\ell M'}=c_{M'}$.  If $\ell\nmid M'$, exactly one $h$ has
$\ell\mid1+hM'$; for it, $(1+hM')/(\ell M')=u/M'$ with $u\ell\equiv1\pmod{M'}$, and the other $\ell-1$
points have exact order $\ell M'$ and are congruent to $1/(\ell M')$ times an element congruent to $1$
modulo $F$; so the relation reads $(\ell-1)c_{\ell M'}+\psi(\tilde\ell)c_{M'}=c_{M'}$, where
$\tilde\ell\in G$ is congruent to $\ell^{-1}$ modulo $M'$.  In both cases $c_{\ell M'}$ is determined by
$c_{M'}$.  Every $M$ with $F\mid M\mid N$ is reached from $F$ by such steps, so $\phi$ is determined by
$c_F$ and $\dim D_\psi\le1$.  As there are $d$ odd characters, $\dim D\le d$.
\end{proof}

\begin{remark}
Over $\Q$, Lemma~\ref{lem:kubert} is a form of Kubert's theorem on the universal odd distribution
\cite{Kub79}.  The lattice $\Lambda_{\mathrm{std}}$ itself need not be saturated (compare
\cite{Das00} for complex gamma monomials): for $N=21$ and $N=55$ the group
$\Z^{N-1}/\Lambda_{\mathrm{std}}$ has torsion $\Z/2\Z$, by the same exact computation as in the proof of
part~(6) of Theorem~\ref{thm:main}.
\end{remark}

\section{The Fermat Jacobian and the inputs}\label{sec:inputs}

\subsection{Morita's function}
We use the following properties of $\Gp$ \cite{Mor75} (see also \cite[(3.1), p.~1237]{Kas24}): it is continuous, $\Gp(0)=1$, and
\begin{equation}\label{eq:fe}
  \Gp(x+1)=-u_p(x)\Gp(x),\qquad u_p(x)=x\ \text{ if }x\in\Zp^\times,\quad u_p(x)=1\ \text{ if }x\in p\Zp .
\end{equation}
Hence $\Gp(x)\Gp(1-x)\in\{1,-1\}$ for $x\in\Zp$: the function $H(x)=\Gp(x)\Gp(1-x)$ satisfies
$H(x+1)/H(x)=u_p(x)/u_p(-x)\in\{1,-1\}$ and $H(0)=\Gp(0)\Gp(1)=-1$, so $H(n)=\pm1$ for integers
$n\ge0$, and the claim follows by continuity and density (for the exact sign at every $p$, see
\cite[Appendix~1, p.~169]{Rob01}).  For $x\in\Q\cap\Zp$ and $n\in\Z$,
\eqref{eq:fe} shows that $\Gp(x+n)/\Gp(x)\in\Q^\times$.

Let $\cV=\Cp^\times/\Qbar^\times$, written additively, and write $[y]$ for the class of
$y\in\Cp^\times$.  The group $\cV$ is torsion free, because a root in $\Cp$ of an algebraic number is
algebraic, and divisible, because $\Cp$ is algebraically closed; so $\cV$ is a $\Q$-vector space.  For
$1\le j\le N-1$ write $\Gamma_j=\Gp(j/N)$.  By the reflection formula $[\Gamma_j]+[\Gamma_{N-j}]=0$, and
in particular $[\Gamma_{N/2}]=0$ when $N$ is even.

\subsection{The Fermat curve}
Let $X_N$ be the smooth projective Fermat curve $X^N+Y^N=Z^N$ over $\Z[1/N]$, with affine chart
$x^N+y^N=1$, and let $I_N$ be the set of pairs $(a,b)$ of integers with $1\le a,b\le N-1$ and
$a+b\ne N$; it has $2g$ elements, $g=(N-1)(N-2)/2$.  The group $\mu_N\times\mu_N$ acts on $X_N$ over
$\Q(\zeta_N)$ by $[u](x,y)=(\zeta x,\zeta'y)$ for $u=(\zeta,\zeta')$.

\begin{citedthm}[{\cite[\S2, p.~198, Lemma~1]{Gro78}; \cite[\S8.1]{Bak26c}}]
For $(a,b)\in I_N$ the differentials $\omega_{a,b}=x^{a-1}y^{b-N}\,dx$ define classes in
$H^1_\dR(X_N/\Q)$ that form a basis, $[u]^*\omega_{a,b}=\zeta^a\zeta'^b\,\omega_{a,b}$ for
$u=(\zeta,\zeta')$, and $\omega_{a,b}\in\Fil^1$ if and only if $a+b<N$.
\end{citedthm}

\begin{citedprop}[{\cite[Proposition~8.3]{Bak26c}}]
Let $p\nmid N$, let $(a,b)\in I_N$, and let $a'=\langle pa\rangle$, $b'=\langle pb\rangle$.  The
crystalline Frobenius $F_p$ of $X_N$ over $\Zp$, which is $\Qp$-linear on $H^1_\dR(X_N/\Qp)$,
satisfies $F_p\,\omega_{a,b}=c_{a,b}\,\omega_{a',b'}$ with $c_{a,b}\in\Qp^\times$ and
\[
  c_{a,b}\doteqa\frac{\Gp\bigl(\langle a'+b'\rangle/N\bigr)}{\Gp(a'/N)\,\Gp(b'/N)} .
\]
\end{citedprop}

Here $F_p$ is carried to de Rham cohomology by the comparison of Berthelot and Ogus \cite{BO83}
for the smooth proper model of $X_N$ over $\Zp$.  At odd $p$ the formula is Coleman's
\cite{Col90}; \cite{Bak26c} proves it for every $p\nmid N$, including $p=2$.

\subsection{The Mumford--Tate torus}
Let $A$ be the Jacobian of $X_N\otimes\Qbar$, an abelian variety of dimension $g$, and let
$V_B=H_1(A(\C),\Q)$, through the fixed embedding $\Qbar\subset\C$ that we choose once and for all.
We identify $H^1(A)$ with $H^1(X_N)$ by pull-back along an Abel--Jacobi map with a base point
defined over $\Q$, for instance $(1:0:1)$; this identification is compatible with the actions of the
automorphisms $[u]$ and of their reductions.  Write $[u]$ also for the automorphism of $A$ induced by
$[u]$.  On $V_B\otimes\C$ the operators $[u]_*$ have joint eigenspaces $L_{a,b}$, $(a,b)\in I_N$, on
which $[u]_*$ acts by $\zeta^a\zeta'^b$: the pairing between $H^1$ and $H_1$ is invariant, so $L_{a,b}$
pairs nontrivially only with the line of $\omega_{a,b}$, and the $2g$ characters are distinct, so each
$L_{a,b}$ is a line.  Let $\mathcal D\subset\GL(V_B\otimes\Qbar)$ be the torus of automorphisms acting
by a scalar on every line $L_{a,b}$ (defined over $\Qbar$ since the $[u]_*$ are), with characters
$e_{a,b}$, $(a,b)\in I_N$, where $e_{a,b}(T)$ is the scalar by which $T$ acts on $L_{a,b}$.  Let
$G_A\subset\GL(V_B)$ be the Mumford--Tate group of $A$ \cite[Definition~4.4]{MilCM}.  For $(a,b)\in I_N$
and $t\in G$ put
\[
  F_{a,b}(t)=\begin{cases}1,&\langle ta\rangle+\langle tb\rangle<N,\\ 0,&\langle ta\rangle+\langle tb\rangle>N.\end{cases}
\]
(The value $\langle ta\rangle+\langle tb\rangle=N$ does not occur, since $t(a+b)\not\equiv0\pmod N$.)

\begin{lemma}\label{lem:MT}
The group $G_{A,\Qbar}$ is a subtorus of $\mathcal D$.  For integers $n_{a,b}$, the character
$\sum_{a,b}n_{a,b}e_{a,b}$ of $\mathcal D$ is trivial on $G_{A,\Qbar}$ if and only if
$\sum_{a,b}n_{a,b}F_{a,b}(t)=0$ for every $t\in G$.
\end{lemma}

\begin{proof}
The automorphisms $[u]$ are endomorphisms of $A$, so their actions on $V_B$ commute with $G_A$
\cite[Proposition~4.5]{MilCM}, and $G_{A,\Qbar}$ preserves each line $L_{a,b}$; so
$G_{A,\Qbar}\subseteq\mathcal D$.  Let $E\subset\End(V_B)$ be the $\Q$-algebra generated by the $[u]_*$.  Its
extension of scalars $E\otimes\Qbar$ is the algebra of all endomorphisms acting by scalars on the lines
$L_{a,b}$, because the $2g$ characters $(a,b)$ are distinct; so $E$ is a commutative semisimple algebra of
dimension $2g$, $A$ has complex multiplication by $E$, and the centralizer $T_E$ of $E$ in $\GL(V_B)$ is
a torus over $\Q$ with $T_{E,\Qbar}=\mathcal D$.  The Mumford--Tate group $G_A$ is the smallest subtorus of
$T_E$ defined over $\Q$ that contains the image of the Hodge cocharacter $\mu$, so its cocharacter group
tensored with $\Q$ is spanned by the conjugates $\sigma\mu$, $\sigma\in\Gal(\Qbar/\Q)$
\cite[I, Example~3.7, pp.~46--47]{DMOS82} (in the revised text \cite[Example~3.7, pp.~25--26]{DelRev}),
\cite[Definition~4.4 and Corollary~4.7, p.~36]{MilCM}.
Normalize $\mu$ so that $\mu(z)$ acts by $z$ on $V^{-1,0}$ and trivially on $V^{0,-1}$; the other
normalization replaces $\mu$ by $\bar\mu$, which changes nothing below.  The line $L_{a,b}$ lies in
$V^{-1,0}$ exactly when it pairs with $H^{1,0}$, that is, when $\omega_{a,b}\in\Fil^1$, that is, when
$a+b<N$.  So, in the basis of $X_*(\mathcal D)$ dual to the $e_{a,b}$, $\mu$ is the function
$(a,b)\mapsto F_{a,b}(1)$ on $I_N$.  The characters $e_{a,b}$ correspond to the embeddings
$\iota_{a,b}\colon E\to\Qbar$, $[u]_*\mapsto\zeta^a\zeta'^b$, and $\sigma\in\Gal(\Qbar/\Q)$ with
$\sigma(\zeta)=\zeta^t$ for $\zeta\in\mu_N$ carries $\iota_{a,b}$ to $\sigma\circ\iota_{a,b}=\iota_{ta,tb}$.
Hence the conjugates of $\mu$ are the functions $\mu_t\colon(a,b)\mapsto F_{a,b}(t)$, $t\in G$ (the
inverse permutation gives the same set, as $t$ runs over $G$).  The character group $X^*(G_{A,\Qbar})$
is torsion free and $X^*(\mathcal D)\to X^*(G_{A,\Qbar})$ is surjective, so a character $\eta$ of
$\mathcal D$ is trivial on $G_{A,\Qbar}$ if and only if $\langle\eta,\lambda\rangle=0$ for every cocharacter
$\lambda$ of $G_{A,\Qbar}$, that is, for every $\mu_t$.  For $\eta=\sum n_{a,b}e_{a,b}$ this is
$\sum_{a,b}n_{a,b}F_{a,b}(t)=0$.
\end{proof}

Accordingly we define an injective linear map
\begin{equation}\label{eq:eps}
  \varepsilon\colon X^*(G_{A,\Qbar})\otimes\Q\longrightarrow\Q^G,\qquad
  \varepsilon\bigl(e_{a,b}|_{G_A}\bigr)=F_{a,b}.
\end{equation}

\subsection{The theorem of the companion paper}\label{subsec:companion}
We quote the part of \cite[Theorem~\BakIthm]{BakI} that we use, in the generality we need, with the
definitions of \cite[\S\S\BakIsecReal--\BakIsecThm]{BakI}.  Let $A$ be an abelian variety over $\Qbar$ that is the
generic fibre, base changed to $\Qbar$, of an abelian scheme $\mathcal A$ over $\Z_{(p)}$, let
$C=\mathcal A\otimes\Fpbar$, and let $G_A\subset\GL(V_B)$ be the Mumford--Tate group.  The realizations
are covariant: $V_\dR$ is the $\Qbar$-dual of $H^1_\dR(A/\Qbar)$, and
$V_\crys=H^1_\crys(\mathcal A\otimes\F_p/\Zp)^\vee\otimes\Qp$.  The comparison
$c_A\colon V_\dR\otimes_{\Qbar}\Cp\to V_\crys\otimes_{\Qp}\Cp$ is the dual of the comparison of
Berthelot and Ogus \cite{BO83} for $\mathcal A$.  Every element $a$ of $\End^0(C)=\End(C)\otimes\Q$
acts on $V_\crys\otimes\breve{\Q}_p$ by covariant functoriality, where $\breve\Q_p$ is the completion of
the maximal unramified extension of $\Qp$ in $\Cp$; this action is a special tensor in the sense of
\cite[\S\BakIsecRead]{BakI}.  For a $\Qbar$-linear form $\xi$ on $\End(V_\dR)$ the number
\[
  \xi\bigl(c_A^{-1}\circ a\circ c_A\bigr)\in\Cp
\]
is a \emph{reading} of $a$ \cite[\S\BakIsecRead]{BakI}.  By \cite[\S\BakIsecThm, Proposition~\BakIprop, and the first
paragraph of the proof of Theorem~\BakIthm, ``Passage to the original variety'', in \S\BakIsecProof]{BakI}, which induces
on $A$ the frames that Proposition~\BakIprop\ gives for an auxiliary abelian variety containing $A$, up to
isogeny, as a summand, there
are algebraic frames, namely a $\Qbar$-basis of $V_\dR$, a basis of a $\Qbar$-vector space $V^0$ and a
$\Q$-basis of $V_B$, identifying the three spaces with $\Qbar^{2g}$ and $\Q^{2g}$, and an injective
homomorphism of $\Q$-algebras $a\mapsto a^0$ from $\End^0(C)$ to the $2g\times2g$ matrices with entries in
$\Qbar$, with the following properties:
\begin{enumerate}[label=\textup{(F\arabic*)}]
\item every endomorphism $\alpha$ of $A$ has the same rational matrix on $V_B$, on $V_\dR$, and, as
  $\bar\alpha^0$ for its reduction $\bar\alpha\in\End(C)$, in the special frame; so $G_A$ is the same
  subgroup of $\GL_{2g}$ in the three frames.  Here the special component of the Hodge tensor of $\alpha$ is
  the special tensor of $\bar\alpha$: its $\ell$-adic class is the specialization of the action of $\alpha$ on
  $V_\ell$, which is the action of $\bar\alpha$, and $\ell$-adic classes determine special tensors
  \cite[Definition~\BakIdef(ii) and Lemma~\BakIlem]{BakI}, as in \cite[\S\BakIsecTwo]{BakI};
\item the matrix $x$ of $c_A$ in these frames lies in $G_A(\Cp)$, and for every $a\in\End^0(C)$ the
  reading $\xi(c_A^{-1}\circ a\circ c_A)$ equals $\xi(x^{-1}a^0x)$, where $\xi$ is read in the de Rham
  frame.
\end{enumerate}
For a finite list $\fz=(\fz_1,\dots,\fz_n)$ of readings $\fz_i=\xi_i(c_A^{-1}\circ a_i\circ c_A)$ put
$\fz(T)=\bigl(\xi_i(T^{-1}a_i^0T)\bigr)_{1\le i\le n}$ for $T\in G_A$, so that $\fz=\fz(x)$, and let
$\cO_\fz\subseteq\A^n_{\Qbar}$ be the Zariski closure of $\fz(G_A(\Qbar))$.

\begin{theorem}[{\cite[Theorem~\BakIthm(c)]{BakI}}]\label{thm:companion}
For every prime $p$ and every finite list $\fz$ of readings as above, the ideal of all polynomials
$P\in\Qbar[Z_1,\dots,Z_n]$ with $P(\fz)=0$ is the ideal of polynomials vanishing on $\cO_\fz$.
\end{theorem}

\section{Proof of Theorem~\ref{thm:main}, parts (1)--(5)}\label{sec:proof}

Let $N\ge3$, $p\nmid N$ and $A$ as in \S\ref{sec:inputs}.  The curve $X_N$ is smooth and proper over
$\Z_{(p)}$ with geometrically connected fibres, so its Jacobian $\mathcal A$ is an abelian scheme over
$\Z_{(p)}$ with generic fibre $J_N$, and $A=J_N\otimes\Qbar$.  Let $\pi\in\End(\mathcal A\otimes\F_p)$ be
the Frobenius endomorphism relative to $\F_p$, and write $\pi$ also for its base change to $C$.  For
$(a,b)\in I_N$ put $(a',b')=(\langle pa\rangle,\langle pb\rangle)$, which lies in $I_N$; the map
$(a,b)\mapsto(a',b')$ is a bijection of $I_N$.  Let $\omega^\vee_{a,b}$ be the basis of $V_\dR$ dual to
the basis $\omega_{a,b}$.

\subsection{Step 1: the numbers \texorpdfstring{$c_{a,b}$}{c\_{a,b}} are readings}
For $(a,b)\in I_N$ let $\xi_{a,b}$ be the $\Qbar$-linear form on $\End(V_\dR)$ that sends $X$ to the
coefficient of $\omega^\vee_{a,b}$ in $X(\omega^\vee_{a',b'})$.

\begin{lemma}\label{lem:readings}
For $(a,b)\in I_N$, $c_{a,b}=\xi_{a,b}\bigl(c_A^{-1}\circ\pi\circ c_A\bigr)$.
\end{lemma}

\begin{proof}
Over $\F_p$ the Frobenius endomorphism of a scheme is its absolute Frobenius, and the crystalline
Frobenius $F_p$ on $H^1_\crys(X_N\otimes\F_p/\Zp)$ is the map it induces, which is $\Zp$-linear since the
Frobenius of $W(\F_p)=\Zp$ is the identity.  The Abel--Jacobi map over $\F_p$ commutes with the
Frobenius endomorphisms, so $\pi^*$ on $H^1_\crys(\mathcal A\otimes\F_p/\Zp)=H^1_\crys(X_N\otimes\F_p/\Zp)$
is $F_p$.  The comparison of Berthelot and Ogus is compatible with pull-back along morphisms of smooth
proper $\Zp$-schemes \cite[Proposition~11.5 and Corollary~11.6 with its proof, pp.~61--62]{IIK21}, applied
here to the Abel--Jacobi map $X_N\to\mathcal A$ over $\Zp$ with base point $(1:0:1)$; so the comparisons for
$X_N$ and for $\mathcal A$ agree under $H^1_\crys(\mathcal A\otimes\F_p/\Zp)=H^1_\crys(X_N\otimes\F_p/\Zp)$,
and under them $\pi^*$ becomes
the operator $\Phi$ on $H^1_\dR(X_N/\Qp)\otimes\Cp$ with $\Phi\omega_{a,b}=c_{a,b}\omega_{a',b'}$.  The action
of $\pi$ on $V_\crys$ is the transpose of $\pi^*$, and $c_A$ is the transpose of the inverse of the
comparison on $H^1$; so $c_A^{-1}\circ\pi\circ c_A$ is the transpose $\Phi^\vee$ of $\Phi$.  It sends
$\omega^\vee_{a',b'}$ to $\sum_{(u,v)}\omega^\vee_{a',b'}(\Phi\omega_{u,v})\,\omega^\vee_{u,v}=c_{a,b}\,\omega^\vee_{a,b}$.
\end{proof}

\subsection{Step 2: the shape of the readings}
Let $f_{a,b}\in\Qbar^{2g}$ be the coordinate vector of $\omega^\vee_{a,b}$ in the de Rham frame of
\S\ref{subsec:companion}.  For $u\in\mu_N(\Qbar)^2$, $[u]_*$ acts on $\omega^\vee_{a,b}$ by
$\zeta^a\zeta'^b$; by (F1) its matrix $R_u$ is also the matrix of $[u]_*$ on $V_B$ in the Betti frame
and the matrix $[\bar u]^0$ of its reduction.  So $f_{a,b}$ spans, in each of the three frames, the line
on which these operators act by $\zeta^a\zeta'^b$; in the Betti frame this line is $L_{a,b}$, and by
Lemma~\ref{lem:MT} every $T\in G_A(\Qbar)$ satisfies $Tf_{a,b}=e_{a,b}(T)f_{a,b}$.

On $X_N\otimes\Fpbar$ one has $\mathrm{Fr}\circ[\bar u]=[\bar u^p]\circ\mathrm{Fr}$, where
$\bar u^p=(\bar\zeta^p,\bar\zeta'^p)$ and $\mathrm{Fr}(x,y)=(x^p,y^p)$, so $\pi[\bar u]=[\bar u^p]\pi$ in
$\End(C)$, and therefore $\pi^0[\bar u]^0=[\bar u^p]^0\pi^0$.  The operator $[\bar u^p]^0=R_{u^p}$ acts on
$f_{c,d}$ by $\zeta^{pc}\zeta'^{pd}$.  Since $[\bar u]^0f_{a',b'}=\zeta^{a'}\zeta'^{b'}f_{a',b'}$, the vector
$\pi^0f_{a',b'}$ lies in the joint eigenspace of the $R_{u^p}$ for the character $\zeta^{a'}\zeta'^{b'}$,
which is the line of $f_{a,b}$, because $(pc,pd)\equiv(a',b')$ forces $(c,d)=(a,b)$.  Hence
\[
  \pi^0f_{a',b'}=\varphi_{a,b}\,f_{a,b}\qquad\bigl((a,b)\in I_N\bigr)
\]
with $\varphi_{a,b}\in\Qbar$, and $\varphi_{a,b}\ne0$ because $\pi$ is invertible in $\End^0(C)$.  For
$T\in G_A(\Qbar)$,
\[
  \xi_{a,b}\bigl(T^{-1}\pi^0T\bigr)=\varphi_{a,b}\,\frac{e_{a',b'}(T)}{e_{a,b}(T)}=\varphi_{a,b}\,\chi_{a,b}(T),
  \qquad\chi_{a,b}:=\bigl(e_{a',b'}-e_{a,b}\bigr)\big|_{G_A}.
\]

\begin{proposition}\label{prop:ideal}
A polynomial $P\in\Qbar[Z_{a,b}:(a,b)\in I_N]$ satisfies $P\bigl((c_{a,b})\bigr)=0$ if and only if
$P\bigl((\varphi_{a,b}[\chi_{a,b}])\bigr)=0$ in the group algebra $\Qbar[X^*(G_{A,\Qbar})]$.  In
particular, for $n\in\Z^{I_N}$ one has $\prod_{a,b}c_{a,b}^{n_{a,b}}\in\Qbar^\times$ if and only if
$\sum_{a,b}n_{a,b}\chi_{a,b}=0$ in $X^*(G_{A,\Qbar})$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:readings} the list $\fz=(c_{a,b})_{(a,b)\in I_N}$ is a list of readings of $\pi$, and
by the computation above $\fz(T)=(\varphi_{a,b}\chi_{a,b}(T))$ for $T\in G_A(\Qbar)$.  As $\Qbar$ is
algebraically closed, $G_A(\Qbar)$ is Zariski dense in the torus $G_{A,\Qbar}$, whose coordinate ring is
the group algebra $\Qbar[X^*(G_{A,\Qbar})]$; so $P$ vanishes on $\cO_\fz$ if and only if the regular
function $T\mapsto P(\fz(T))$, which is $P((\varphi_{a,b}[\chi_{a,b}]))$, is zero.  The first assertion
is therefore Theorem~\ref{thm:companion}.  If $\sum n\chi=0$, the binomial
$Z^{n^+}-\varphi^nZ^{n^-}$ maps to zero, so it vanishes at $(c_{a,b})$, and $c^n=\varphi^n\in\Qbar^\times$.
Conversely, if $c^n=\beta\in\Qbar^\times$, then $Z^{n^+}-\beta Z^{n^-}$ vanishes at $(c_{a,b})$, so
$\varphi^{n^+}[\sum n^+\chi]=\beta\varphi^{n^-}[\sum n^-\chi]$ in the group algebra, whose group elements
are linearly independent; hence $\sum n^+\chi=\sum n^-\chi$.
\end{proof}

\subsection{Step 3: the classes of the gamma values}
Let $\mathcal B\subseteq\cV$ be the subgroup generated by the classes $[c_{a,b}]$, and
$\cG\subseteq\cV$ the subgroup generated by the classes $[\Gamma_j]$, $1\le j\le N-1$.  By
Proposition~\ref{prop:ideal} the map $[\prod c^n]\mapsto\sum n\chi_{a,b}$ is a well-defined injective
homomorphism $\theta\colon\mathcal B\to X^*(G_{A,\Qbar})$.  By \cite[Proposition~8.3]{Bak26c},
\begin{equation}\label{eq:cclass}
  [c_{a,b}]=[\Gamma_{\langle a'+b'\rangle}]-[\Gamma_{a'}]-[\Gamma_{b'}]\qquad\bigl((a,b)\in I_N\bigr),
\end{equation}
so $\mathcal B\subseteq\cG$.

\begin{lemma}\label{lem:telescope}
Let $(\delta_j)_{1\le j\le N-1}$ be elements of a $\Q$-vector space with $\delta_j+\delta_{N-j}=0$ for all
$j$ and $\delta_{\langle a'+b'\rangle}=\delta_{a'}+\delta_{b'}$ for all $(a',b')\in I_N$.  Then every
$\delta_j=0$.  Moreover $N\cG\subseteq\mathcal B$.
\end{lemma}

\begin{proof}
Fix $j$ and let $N'=N/\gcd(j,N)\ge2$.  If $N'=2$, then $j=N-j$ and $2\delta_j=0$.  If $N'\ge3$, then for
$1\le k\le N'-2$ the integers $j$, $kj$ and $(k+1)j$ are not divisible by $N$, so
$(j,\langle kj\rangle)\in I_N$, and
\[
  0=\sum_{k=1}^{N'-2}\bigl(\delta_{\langle(k+1)j\rangle}-\delta_{\langle kj\rangle}-\delta_j\bigr)
   =\delta_{\langle(N'-1)j\rangle}-(N'-1)\delta_j=\delta_{N-j}-(N'-1)\delta_j=-N'\delta_j ,
\]
as $(N'-1)j\equiv-j\pmod N$.  So $\delta_j=0$.  For the second assertion apply the same computation to
the classes $[\Gamma_j]$: by \eqref{eq:cclass}, for $(a',b')\in I_N$ the element
$[\Gamma_{\langle a'+b'\rangle}]-[\Gamma_{a'}]-[\Gamma_{b'}]$ is $[c_{a,b}]$ with
$(a,b)=(\langle p^{-1}a'\rangle,\langle p^{-1}b'\rangle)$, and $[\Gamma_j]+[\Gamma_{N-j}]=0$; so
$-N'[\Gamma_j]\in\mathcal B$ when $N'\ge3$, and $[\Gamma_j]=0$ when $N'=2$.
\end{proof}

Since $\cV$ is a $\Q$-vector space, $\theta$ extends to an injective $\Q$-linear map
$\theta_\Q\colon\Q\mathcal B=\Q\cG\to X^*(G_{A,\Qbar})\otimes\Q$.  Put $\gamma_j=\theta_\Q([\Gamma_j])$.

\begin{lemma}\label{lem:gammaclass}
For $1\le j\le N-1$, $\varepsilon(\gamma_j)=h_j$, where
$h_j(t)=\bigl(\langle tj\rangle-\langle p^{-1}tj\rangle\bigr)/N$ for $t\in G$.
\end{lemma}

\begin{proof}
For $(c,d)\in I_N$ and $t\in G$, $\langle tc\rangle+\langle td\rangle$ equals $\langle t(c+d)\rangle$ if it is
less than $N$ and $\langle t(c+d)\rangle+N$ otherwise, so
$F_{c,d}(t)=1+\bigl(\langle t(c+d)\rangle-\langle tc\rangle-\langle td\rangle\bigr)/N$.  Hence, for
$(a,b)\in I_N$,
\[
  \varepsilon\bigl(\theta[c_{a,b}]\bigr)=F_{a',b'}-F_{a,b}=h_{\langle a'+b'\rangle}-h_{a'}-h_{b'} ,
\]
since $p^{-1}a'\equiv a$ and $p^{-1}b'\equiv b$.  By \eqref{eq:cclass},
$\varepsilon(\gamma_{\langle a'+b'\rangle})-\varepsilon(\gamma_{a'})-\varepsilon(\gamma_{b'})$ is the same
function.  Both families satisfy the reflection relation: $\gamma_j+\gamma_{N-j}=\theta_\Q(0)=0$, and
$h_j+h_{N-j}=(N-N)/N=0$.  By Lemma~\ref{lem:telescope} applied to
$\delta_j=\varepsilon(\gamma_j)-h_j$, the two families are equal.
\end{proof}

\subsection{Step 4: proof of parts (1)--(3)}
By \eqref{eq:Mcolumns}, $N h_j(pt)=\langle ptj\rangle-\langle tj\rangle=M_{p,N}[t,j]$.

\emph{Part (1).}  For $m\in\Z^{N-1}$, $\prod_j\Gamma_j^{m_j}\in\Qbar^\times$ if and only if
$\sum_jm_j[\Gamma_j]=0$ in $\cV$, if and only if $\sum_jm_j\gamma_j=0$ ($\theta_\Q$ is injective), if and
only if $\sum_jm_jh_j=0$ ($\varepsilon$ is injective, Lemma~\ref{lem:gammaclass}), if and only if
$M_{p,N}m=0$, replacing $t$ by $pt$.

\emph{Part (2).}  By Proposition~\ref{prop:ideal}, the $\Qbar$-algebra $\Qbar[c_{a,b}]\subset\Cp$ is
isomorphic to the subalgebra of $\Qbar[X^*(G_{A,\Qbar})]$ generated by the $\varphi_{a,b}[\chi_{a,b}]$,
by an isomorphism sending $c_{a,b}$ to $\varphi_{a,b}[\chi_{a,b}]$; it extends to the fraction fields, and
sends a Laurent monomial $c^n$ to $\varphi^n[\sum n\chi]$.  Let $J\subseteq\{1,\dots,N-1\}$.  By
Lemma~\ref{lem:telescope}, for each $j$ there are $n^{(j)}\in\Z^{I_N}$ and $\alpha_j\in\Qbar^\times$ with
$\Gamma_j^{N}=\alpha_j c^{n^{(j)}}$, and $\theta([c^{n^{(j)}}])=N\gamma_j$.  So
$\Qbar(\Gamma_j:j\in J)$ is algebraic over $\Qbar(c^{n^{(j)}}:j\in J)$, which is isomorphic to the field
generated over $\Qbar$ by the elements $[N\gamma_j]$ of the group algebra.  By the fact recorded before
Lemma~\ref{lem:kubert}, its transcendence degree is the rank of the subgroup generated by the $N\gamma_j$,
$j\in J$, that is, $\dim_\Q\Span\{\gamma_j:j\in J\}=\dim_\Q\Span\{h_j:j\in J\}$, which is the rank of the
columns of $M_{p,N}$ indexed by $J$.

\emph{Part (3).}  By part (2), \eqref{eq:Mcolumns} and Lemma~\ref{lem:span}, the transcendence degree of
the whole family is $\dim(S-1)\Odd(G)$, and Lemma~\ref{lem:count} gives its value.

\subsection{Step 5: proof of parts (4) and (5)}
\emph{Part (4).}  By part (2) and \eqref{eq:Mcolumns}, the transcendence degree is the dimension of
$(S-1)\Span\{B_j:j\in G\}$.  By Lemma~\ref{lem:coprime} this span is, over $\C$, the sum of the lines
$\C\chi$, $\chi\in\Xi$, and $S-1$ acts on $\C\chi$ by $\chi(p)-1$; so the dimension is
$\#\{\chi\in\Xi:\chi(p)\ne1\}$.

\emph{Part (5).}  The group $\cG$ is finitely generated and torsion free, hence free; by the proof of parts (2) and (3) its rank is $r=\#\{\chi\text{ odd}:\chi(p)\ne1\}$.  Choose monomials
$w_1,\dots,w_r$ in the $y_j=\Gamma_j$ whose classes form a basis of $\cG$.  Then $y_j=\lambda_jw^{k_j}$
with $\lambda_j\in\Qbar^\times$ and $k_j\in\Z^r$, and $\Qbar(y)=\Qbar(w)$ has transcendence degree $r$ by
part (3), so $w_1,\dots,w_r$ are algebraically independent over $\Qbar$.  The ideal of relations of the
$y_j$ is therefore the kernel of $Y_j\mapsto\lambda_jW^{k_j}$, which by Lemma~\ref{lem:monomial} is the
prime ideal generated by the $Y^{m^+}-\lambda^mY^{m^-}$ with $\sum_jm_jk_j=0$.  This condition says that
$\sum_jm_j[y_j]=0$, that is, $m\in L_{p,N}$ by part (1); and then $\lambda^m=y^m=\lambda(m)$.  The lattice
$L_{p,N}$ is the kernel of an integer matrix, hence saturated.  The map $m\mapsto\lambda(m)$ is a
homomorphism $L_{p,N}\to\Qbar^\times$; as $\Qbar^\times$ is divisible, it extends to a homomorphism
$\Z^{N-1}\to\Qbar^\times$, with values $\rho_j$ on the basis vectors.  Substituting $Y_j=\rho_jY'_j$ gives
$Y^{m^+}-\lambda(m)Y^{m^-}=\rho^{m^+}\bigl(Y'^{m^+}-Y'^{m^-}\bigr)$, so the ideal becomes the lattice ideal
of $L_{p,N}$.  For $J\subseteq\{1,\dots,N-1\}$ run the same argument with the subgroup generated by the
$[y_j]$, $j\in J$, whose rank is the transcendence degree of part (2): the ideal of relations among the
$y_j$, $j\in J$, is generated by the $Y^{m^+}-\lambda^mY^{m^-}$ with $m\in\Z^J$ and
$\prod_{j\in J}y_j^{m_j}\in\Qbar^\times$, that is, with $m\in L_{p,N}$ supported on $J$.

\section{Proof of Theorem~\ref{thm:main}(6) and of Theorem~\ref{thm:allN}}\label{sec:six}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main}(6)}]
Let $\Lambda$ be the lattice generated by the listed vectors.  By \eqref{eq:Mcolumns}, $M_{p,N}=N(S-1)b$,
where $S$ permutes the rows of $b$.  The reflection and multiplication vectors lie in $\ker b$ by
Lemma~\ref{lem:kubert}, hence in $L_{p,N}$.  For a Gross--Koblitz vector,
$\sum_{i=0}^{f_j-1}(S-1)B_{p^ij}=\sum_i\bigl(B_{p^{i+1}j}-B_{p^ij}\bigr)=B_{p^{f_j}j}-B_j=0$, since $SB_k=B_{pk}$
and $p^{f_j}j\equiv j\pmod N$.  So $\Lambda\subseteq L_{p,N}$.

Conversely let $m\in L_{p,N}$ and $w=bm$.  The columns of $b$ lie in $\Odd(G)$, so $w\in\Odd(G)$ and
$(S-1)w=0$.  Put $\mathsf A=\sum_{i=0}^{f-1}S^i$, $f=\ord_N(p)$; since $S^f=1$, $\mathsf A$ maps $\Odd(G)$
onto the $S$-invariant odd functions, so $\mathsf A(\Odd(G))\ni w$.  For the orbit $O$ of $j_0$ under
multiplication by $p$, $b\,\mathbf 1_O=\sum_{j\in O}B_j=(|O|/f)\,\mathsf A B_{j_0}$, because $p^ij_0$ runs
over $O$ exactly $f/|O|$ times as $i$ runs from $0$ to $f-1$.  By Lemma~\ref{lem:span} the $B_{j_0}$ span
$\Odd(G)$, so there is $g$ in the $\Q$-span of the Gross--Koblitz vectors with $bg=w$.  Then $m-g\in\ker
b\otimes\Q$, which is the $\Q$-span of the reflection and multiplication vectors by
Lemma~\ref{lem:kubert}.  So $L_{p,N}\otimes\Q=\Lambda\otimes\Q$, and since $L_{p,N}$ is saturated it is
the saturation of $\Lambda$.  Since $L_{p,N}$ is saturated and $\Lambda\otimes\Q=L_{p,N}\otimes\Q$, the
index $[L_{p,N}:\Lambda]$ is the order of the torsion subgroup of $\Z^{N-1}/\Lambda$, that is, the product
of the invariant factors of the integer matrix whose rows are the listed generators.  For
$(N,p)=(21,31)$, where $p\equiv10\pmod{21}$, this matrix has rank $15$ and a single invariant factor $2$
different from~$1$; for $(N,p)=(55,89)$, where $p\equiv34\pmod{55}$, it has rank $44$ and invariant
factors $2,2$ different from~$1$.  So the indices are $2$ and $4$.  The computation is exact; the script
\texttt{snf\_indices.py} and its output \texttt{snf\_indices.out} are supplied with this paper as
ancillary files.
\end{proof}

\begin{remark}\label{rem:classical}
The inclusion $\Lambda\subseteq L_{p,N}$ proved above is a statement about integer vectors.  For the
values of $\Gp$, the corresponding relations hold by the reflection formula of \S\ref{sec:inputs}, the
Gauss multiplication formula modulo $\Qbar^\times$ (\cite[Proposition~3.1, (3.2), p.~1238]{Kas24} for
odd $p$; \cite[\S3.2, proof of Theorem~2]{Bak26a} for every multiplier prime to $p$), and the
Gross--Koblitz formula \cite[Theorem~1.7, p.~571]{GK79} for odd $p$, and \cite[Theorem~4, p.~168]{Rob01},
which holds for every prime $p$, including $p=2$.  Hence the classes $[\Gamma_j]$ satisfy every relation
in $\Lambda$, their span in $\cV$ has dimension at most $N-1-\rank\Lambda=\rank M_{p,N}$, the span of the
$[\Gamma_j]$, $j\in J$, has dimension at most the rank of the $J$-columns of $M_{p,N}$, and, since a power
of each $\Gamma_j$ is an algebraic multiple of a Laurent monomial in numbers representing a basis of the
span, the inequality $\le$ in parts (2) and (3) follows without Theorem~\ref{thm:companion}.
\end{remark}

\begin{remark}\label{rem:fourteen}
For $N=14$ the odd characters modulo $14$ are the three odd characters of conductor $7$, and the one
of order two takes the value $1$ at $2$.  So part (4) gives transcendence degree $2$ for the values
$\Gp(j/14)$ with $j$ odd and $j\ne7$, unless $p\equiv1\pmod7$, where it is $0$; by part (3) the whole
family has transcendence degree $3$ for $p\equiv3,5,13\pmod{14}$ and $2$ for $p\equiv9,11\pmod{14}$.  The
vector $e_1+e_9+e_{11}$ lies in $\ker b$, so $\Gp(1/14)\Gp(9/14)\Gp(11/14)$ is algebraic for every
$p\nmid14$.  It is the $p$-adic counterpart of the identity $\Gamma(1/14)\Gamma(9/14)\Gamma(11/14)=4\pi^{3/2}$,
with which Wang \cite[\S1, p.~1]{Wan26} and Zhang and Yang \cite[Proposition~2.1, p.~3]{ZY26} show that
the coprime-numerator form of a conjecture of Gun, Murty and Rath (see \cite[\S2]{ZY26}), which predicts the transcendence degree $1+\varphi(N)/2$ for $\pi$ and the values
$\Gamma(j/N)$ with $(j,N)=1$, fails at $N=14$.
\end{remark}

\begin{remark}[The Frobenius determinant]\label{rem:frobdet}
A second proof of the lower bounds in Theorem~\ref{thm:main} can be given as follows.  Let $p\nmid N$.  For
integers $a,b$ with $a,b,a+b\not\equiv0\pmod N$ let $V_{a,b}\subset H^1_\dR(X_N/\Qbar)$ be the line on which
$(\zeta,\zeta')\in\mu_N\times\mu_N$ acts by pull-back through $\zeta^a\zeta'^b$; it is spanned by
$\omega_{\langle a\rangle,\langle b\rangle}$, which is holomorphic if and only if $\langle a\rangle+\langle b\rangle<N$.
For $a\not\equiv0$ put $V_a=\bigoplus_{b\not\equiv0,-a}V_{a,b}$, of dimension $N-2$.  Since $X_N$ has a smooth
model over $\Zp$, the $p$-power Frobenius $\pi$ of the reduction of $J_N$ is an endomorphism
defined over $\F_p$, and the comparison isomorphism carries it to the $\Qp$-linear crystalline Frobenius
$F_p$, which maps $V_a$ onto $V_{pa}$.  For $1\le j<N$ put $a_j=\langle-p^{-1}j\rangle$.  Then, with
determinants taken in $\Qbar$-rational bases,
\[
  \det\bigl(F_p\colon V_{a_j}\to V_{-j}\bigr)\in\Qbar^{\times}\,\Gp(j/N)^N .
\]
In this remark $H^1$ carries the pull-back action, and $\mu_t$ ($t\in(\Z/N\Z)^\times$) denotes the conjugate
of the Hodge cocharacter that acts by $z$ on $V_{a,b}$ if $\langle ta\rangle+\langle tb\rangle<N$ and trivially
otherwise; with the covariant action on $V_\dR=(H^1_\dR)^\vee$ of \S\ref{subsec:companion}, the readings of
$\pi$ are the entries of the transposed matrix, the same numbers, and the exponent below changes at most by a
sign, which changes no kernel and no rank.  The Mumford--Tate group $G_A$ of $J_N$ is diagonal in
the basis $(\omega_{a,b})$ (Lemma~\ref{lem:MT} and Step~2 of \S\ref{sec:proof}), so in the frames of \S\ref{subsec:companion} the function
$T\mapsto\det(T^{-1}\pi^0T\colon V_{a_j}\to V_{-j})$ on $G_A$, whose value at the comparison point is the
determinant above, is a nonzero constant times the character $T\mapsto\det(T|_{V_{a_j}})/\det(T|_{V_{-j}})$.
On $\mu_t$ this character is $z\mapsto z^{-M_{p,N}[p^{-1}t,\,j]}$.

Indeed, by \cite[Proposition~8.3]{Bak26c}, $F_p\,\omega_{a,b}=c_{a,b}\,\omega_{a',b'}$ with
$(a',b')=(\langle pa\rangle,\langle pb\rangle)$ and
$c_{a,b}\in\Qbar^{\times}\Gp(\langle a'+b'\rangle/N)/(\Gp(a'/N)\Gp(b'/N))$.  For $a=a_j$ one has $a'=N-j$; as
$b$ runs over the residues $b\not\equiv0,-a_j$, the residue $b'$ runs over the nonzero residues other than
$j$, and $\langle a'+b'\rangle$ over those other than $N-j$.  So
$\prod_bc_{a_j,b}\in\Qbar^{\times}\Gp(j/N)\,\Gp(1-j/N)^{1-N}=\Qbar^{\times}\Gp(j/N)^N$ by the reflection
formula.  For the weight, $\mu_t$ acts by $z$ on exactly $N-1-\langle ta\rangle$ of the lines of $V_a$, so the
exponent is $(N-1-\langle ta_j\rangle)-(N-1-\langle-tj\rangle)=\langle p^{-1}tj\rangle-\langle tj\rangle
=-M_{p,N}[p^{-1}t,j]$.  Applying Theorem~\ref{thm:companion} to the entries of $T^{-1}\pi^0T$ and restricting to
the product of the $\mu_t$ turns every algebraic relation among the numbers $\Gp(j/N)^N$ into a relation among
these characters, which gives the lower bounds of Theorem~\ref{thm:main}.
\end{remark}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:allN}}]
For $x\in\Q\cap\Zp$ the number $x-\{x\}$ is an integer, so $\Gp(x)\doteqa\Gp(\{x\})$ by \S\ref{sec:inputs},
and $g_x=g_{\{x\}}$.  Given $X$, let $M$ be a common denominator of its elements, prime to $p$.  If
$M\le2$, every $\Gp(x)$, $x\in X$, is algebraic, as $\Gp(0)=1$ and $\Gp(1/2)^2=\pm1$, and every $g_x$ is
zero, as $\{pt/2\}=\{t/2\}=\tfrac12$ for odd $t$ and $p$; so both assertions hold.  Let $M\ge3$ and
$j_x=M\{x\}\in\{0,\dots,M-1\}$.  Then $\Gp(x)\doteqa\Gp(j_x/M)$, with $\Gp(0)=1$, and $g_x$ is the pull-back
to $\widehat\Z^{(p')\times}$ of the function $t\mapsto(\langle ptj_x\rangle-\langle tj_x\rangle)/M$ on
$(\Z/M\Z)^\times$, which is $M^{-1}$ times the column of $M_{p,M}$ indexed by $j_x$ (and zero when
$j_x=0$).  Pull-back is injective, so the first two assertions are parts (2) and (1) of
Theorem~\ref{thm:main} at level $M$.

For the last assertion, the second assertion shows that $[\Gp(x)]\mapsto g_x$ extends to a well-defined
injective $\Q$-linear map from the span of the classes $[\Gp(x)]$, $x\in\Q\cap\Zp$, to the functions on
$\widehat\Z^{(p')\times}$, whose image is the span of the $g_x$.  For $x\notin\Z$ put
$\beta_x(t)=\{tx\}-\tfrac12$; then $g_x=S\beta_x-\beta_x$, and $g_x=0$ for $x\in\Z$.  So the image is
$(S-1)U^-$, and $S$ preserves $U^-$ since $S\beta_x=\beta_{px}$.  Hence the span of the classes is
isomorphic to $(S-1)U^-$, and $S-1$ induces an isomorphism $U^-/(U^-)^S\to(S-1)U^-$ sending
$\beta_x+(U^-)^S$ to $g_x$; composing the first isomorphism with the inverse of this one gives the map of the theorem.
\end{proof}

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, drafting, manuscript
organization, citation checking and language editing.  The author reviewed and
approved the final manuscript and accepts full responsibility for its contents.

\end{document}